\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=25mm]{geometry}
\usepackage{amsthm}
\newtheoremstyle{paper}{5pt}{5pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Exponential Approximation of Harmonic Exit Laws from Cauchy Samples},
  pdfauthor={Etsuo Kato},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\title{Exponential Approximation of Harmonic Exit Laws\\from Cauchy Samples}
\author{Etsuo Kato}
\date{3 January 2027}

\begin{document}
\maketitle

\section*{Abstract}\label{abstract}

We approximate harmonic measure on a disk obtained by gluing the edges of an exponential cell. A randomized rule takes exactly \(n\) Cauchy observations and outputs a point on the boundary. We measure its error in total variation after averaging over the observations. On \(L+\delta V\), with \(L\) the branch point and \(V\) a fixed compact set with interior in the inward cone, both limiting exponential rates have order \(\delta^2\) as \(\delta\downarrow0\). For every sample size we determine the improvement over uniform output up to constants in the exponent. In particular, when \(n\delta^2\to1\), the error is \(\delta^\kappa\exp[-\Theta(\log(1/\delta)/\log\log(1/\delta))]\), where \(\kappa\) is the local growth exponent. On pseudohyperbolic disks of radius \(r\) about a fixed regular point, both rates grow as \(\log(1/r)\) when \(r\downarrow0\). To bound the error from above we modify signed polynomial estimators and restore low Fourier frequencies on small disks. To bound it from below we continue a single moment around the branch point.

\textbf{Keywords.} Comparison of experiments, harmonic measure, Cauchy family, randomized simulation, analytic continuation.

\section{The experiment and the rates}\label{sec:1}

Fix \(\lambda>1/e\). Write \(\mathbb H\) for the upper half-plane, \(\mathbb D\) for the unit disk and \(\mathbb T\) for its boundary, with normalized arc length \(\sigma\). Let \(F(z)=e^{\lambda z}\) and let \(L=a+id\) be the fixed point of \(G(z)=\operatorname{Log}(z)/\lambda\) in \(\mathbb H\), using the principal logarithm. Put \[
D=\{z\in\mathbb H:\Re z>a,\ |z|<|L|\}.
\] Adjoin the two sides and the bottom segment to \(D\), leaving out \(L\). Identify \(a+iy\) and \(F(a+iy)\) for \(0\le y<d\) and fill the end at \(L\) by one point \(o\). Since \(F(a)=|L|\), the bottom segment \([a,|L|]\) closes to a circle. The resulting surface \(X_+\) has disk coordinate \(\Psi\) with \(\Psi(o)=0\) (Section~\ref{sec:2}). We use \(\Psi(z)\) for the coordinate of the image of \(z\in D\).

The \textbf{exit law} \(Q_z\) is harmonic measure on this boundary seen from \(z\), transported to \(\mathbb T\) by \(\Psi\). Equivalently it is the exit distribution of disk Brownian motion started at \(\Psi(z)\). Thus \[
Q_z(du)=P_z(u)\,\sigma(du),\qquad
P_z(u)=\frac{1-|\Psi(z)|^2}{|u-\Psi(z)|^2},\qquad
\int_{\mathbb T}u\,Q_z(du)=\Psi(z).
\] Rotating the coordinate rotates all outputs together and leaves the problem unchanged.

We observe independent samples with common law \(C_z(dx)=(\Im z)/(\pi|x-z|^2)\,dx\) on \(\mathbb R\). For a compact \(K\subset D\) define \[
\varepsilon_n(K)=\inf_J\sup_{z\in K}\|C_z^{\otimes n}J-Q_z\|_{\rm TV},
\qquad \|P-Q\|_{\rm TV}=\sup_E|P(E)-Q(E)|.
\] The infimum runs over Markov kernels from \(\mathbb R^n\) to \(\mathbb T\), allowing independent randomness. This is Le Cam's one-sided deficiency from the sample experiment to the exit experiment \cite{LeCam}, in our normalization. Let \(\Lambda_-(K)\) and \(\Lambda_+(K)\) denote the liminf and limsup of \(-n^{-1}\log\varepsilon_n(K)\) as \(n\to\infty\), with \(-\log 0=+\infty\).

Let \(V\) be compact with nonempty interior in the open cone \(\{\Re v>0,\ \Re(\bar L v)<0\}\). For fixed \(w\in D\) put \[
K_\delta=L+\delta V,\qquad
B_w(r)=\{z\in\mathbb H:|\phi_w(z)|\le r\},\qquad
\phi_w(z)=\frac{z-w}{z-\bar w}.
\] Both sets lie in \(D\) for sufficiently small positive \(\delta,r\), respectively.

\begin{theorem}\label{result:1.1}
For every compact \(K\subset D\) with nonempty interior, \(0<\Lambda_-(K)\le\Lambda_+(K)<\infty\). For both limiting rates, \[
\Lambda_\pm(K_\delta)\asymp_{\lambda,V}\delta^2,\qquad
\Lambda_\pm(B_w(r))\asymp_{\lambda,w}\log(1/r)
\quad(\delta,r\downarrow0).
\] More precisely, with \(\kappa\) as in Section~\ref{sec:2}, some \(0<\beta<1\) and \(c,C>0\) depending only on \(\lambda,V\) satisfy 
\begin{equation}\label{eq:budget}
c\,\delta^{\kappa/\beta} e^{-Cn\delta^2}
\le \varepsilon_n(K_\delta)
\le C\,\delta^\kappa e^{-cn\delta^2}
\end{equation} for every \(n\ge1\) and \(0<\delta\le\delta_0\), where \(\delta_0\) depends only on \(\lambda,V\).
\end{theorem}

The rates take the limit in \(n\) first. By monotonicity of the error, the estimate \(\Lambda_\pm\asymp\delta^2\) extends to any sets sandwiched between \(L+\delta V_1\) and \(L+\delta V_2\) for two fixed admissible sets. Near \(L\), the second moment of a one-sample likelihood differs from one by \(O(\delta^2)\), giving the scale \(n\delta^2\). The multiplier affects the size of the exit signal through \(\kappa\) but leaves the power two in the rate unchanged. At a fixed regular point, the available analytic neighborhood stays fixed while the observed parameter disk shrinks.

Theorem~\ref{result:6.1} gives a uniform bound when \(n\) varies with \(\delta\). Write \(t=n\delta^2\) and \(\mathcal L_\delta=\log(1/\delta)\). The error divided by \(\delta^\kappa\) lies between \(ce^{-C\Phi}\) and \(Ce^{-c\Phi}\), where \(\Phi=t\) for \(t\ge\mathcal L_\delta\) and \(\Phi=\mathcal L_\delta/(1+\log(\mathcal L_\delta/t))\) for smaller budgets.

For example, if \(n=\lfloor\delta^{-2}\rfloor\), the error is \(o(\delta^\kappa)\) but remains \(\delta^{\kappa+o(1)}\). Thus a vanishing relative error need not improve the power of \(\delta\).

The geometric construction and harmonic law come from \cite{KatoAbel,KatoBayesian}. Here we ask how closely a fixed sample budget can reproduce the law. Exact coin simulation \cite{NacuPeres} allows a random stopping time. In our setting, signed kernels provide a useful intermediate step, as in statistical reductions \cite{Lou}. Section~\ref{sec:4} shows how to retain high-order moment matching after enforcing positivity.

\textbf{Why averaging matters.} On a fixed interior ball the alternative risk \(\sup_z\mathbb E_z\|J(X,\cdot)-Q_z\|_{\rm TV}\) is at least \(c/\sqrt n\). Indeed, take its center \(w\) and \(z=w+h/\sqrt n\) for small fixed real \(h>0\). The restriction of \(\Psi\) to \(D\) is injective and holomorphic, so \(\Psi'(w)\ne0\). Hence \[
\|Q_w-Q_z\|_{\rm TV}\ge\tfrac12|\Psi(w)-\Psi(z)|\ge c h/\sqrt n,
\] where \(c\) may depend on the ball. The density ratio \(f_z/f_w\) differs uniformly from one by \(O(h/\sqrt n)\), where \(f_z=dC_z/dx\). Its mean under \(C_w\) is one, so the product chi-squared divergence is at most \(e^{Ch^2}-1\). Cauchy--Schwarz makes the product total variation at most \(1/2\) for small \(h\). The mass of the common part is \[
\int\min(f_w^{\otimes n},f_z^{\otimes n})\,dx
=1-\|C_w^{\otimes n}-C_z^{\otimes n}\|_{\rm TV}\ge1/2.
\] Integrating the triangle inequality against this common part bounds the sum of the two risks below by half the target distance. This proves the claim. Averaging the output law before taking the distance allows cancellation.

\section{The branch of the first moment}\label{sec:2}

Set \(\theta=\lambda d=\arg L\in(0,\pi)\). From \(L=F(L)\), \[
\mathfrak m=\lambda L=\theta\cot\theta+i\theta,\qquad
\lambda=(\theta/\sin\theta)e^{-\theta\cot\theta}.
\] The right side ranges from \(1/e\) to infinity and its logarithmic derivative times \(\theta\) is \((1-\theta\cot\theta)^2+\theta^2\). This proves existence and uniqueness. Write \[
\mu=\operatorname{Log}\mathfrak m=\log(\theta/\sin\theta)+i\theta,\qquad
\alpha=\frac{2\pi i}{\mu}=\kappa+i\omega.
\] Both \(\kappa=2\pi\theta/|\mu|^2\) and \(\omega=2\pi\log(\theta/\sin\theta)/|\mu|^2\) are positive.

We use the linearization and quotient construction of \cite[Sections 2.1 and 3.1--3.2]{KatoAbel} and the filled disk and harmonic measure of \cite[Sections 7.2--7.3]{KatoBayesian}. Let \(\chi\) be the Koenigs coordinate of \(G\) with \(\chi(L)=0\), \(\chi'(L)=1\) and \(\chi(Gz)=\chi(z)/\mathfrak m\). Across the seam the lifted logarithm changes by \(\mu\). The coordinate at the filled end is therefore \(\exp((2\pi i/\mu)\log\chi)=\chi^\alpha\). The quotient construction in \cite[Lemma 2.1 and Section 3.1]{KatoAbel} gives injectivity of this chart at the filled end. Since \(\Psi\) is also a local coordinate there, the transition between the two charts is biholomorphic. Thus on the inward sector 
\begin{equation}\label{eq:chart}
\Psi(z)=H(\chi(z)^\alpha),\qquad H(0)=0,\quad H'(0)=A\ne0,
\end{equation} where \(H\) is a holomorphic change of coordinate. Expanding \(\chi(L+\delta v)=\delta v(1+O(\delta))\) and then \(H\) gives 
\begin{equation}\label{eq:expansion}
\Psi(L+\delta v)=A\delta^\alpha v^\alpha+
O(\delta^{\kappa+\min(1,\kappa)}).
\end{equation} This holds uniformly on a neighborhood of \(V\) and along any fixed finite chain of continuation disks avoiding \(v=0\), with the corresponding branches. One positive turn multiplies the leading term by \(e^{2\pi i\alpha}\), of modulus \(e^{-2\pi\omega}<1\). Thus the first moment detects the branch even as the laws converge to \(\sigma\).

\section{Positive local densities}\label{sec:3}

For \(X\sim C_z\) let \(Y=\phi_w(X)\) and \(\zeta=\phi_w(z)\). By conformal invariance of harmonic measure, \(Y\) has the disk Poisson law at \(\zeta\) (see also \cite{McCullagh} for the Cauchy transformation). In particular \(\mathbb E_z Y^j=\zeta^j\) for \(j\ge0\), and \(Y\) is uniform when \(z=w\).

\begin{lemma}\label{result:3.1}
For \(N\) circle observations let \(U_j\) be the average product over all \(j\)-element subsets, \(U_0=1\), and \(p=|N^{-1}\sum_iY_i|\). Then for \(1\le j\le N\), \[
|U_j|\le [e^{3/2}(p+\sqrt{j/N})]^j.
\]
\end{lemma}

\emph{Proof.} The coefficient of \(\xi^j\) in \(\prod_i(1+\xi Y_i)\) is \(\binom Nj U_j\). On \(|\xi|=h\), \[
|1+\xi Y_i|^2=1+2\Re(\xi Y_i)+h^2\le\exp(2\Re(\xi Y_i)+h^2).
\] The product has modulus at most \(\exp(Nhp+Nh^2/2)\). Take \(h=(j/N)/(p+\sqrt{j/N})\). The exponent is at most \(3j/2\), and Cauchy's estimate with \(\binom Nj\ge(N/j)^j\) proves the bound. \(\square\)

\begin{proposition}\label{result:3.2}
Let the observations be independent with the disk Poisson law at \(\zeta\), and denote expectation for these observations by \(\mathbb E_\zeta\). Suppose a probability density relative to \(\sigma\) has expansion \[
P(\zeta,u)=\sum_{j,k\ge0} b_{jk}(u)\zeta^j\bar\zeta^k,\qquad
b_{00}\ge b>0,\quad |b_{jk}|\le M S R^{-j-k}\quad(j+k>0),
\] for \(|\zeta|<R\), with \(0<R,S\le1\). There are \(\rho,\eta_0\in(0,1)\) depending only on \(b,M\) such that for each fixed \(0<\eta\le\eta_0\) two independent blocks of size \(N\) yield a random density \(G_0\ge b/2\) satisfying 
\begin{equation}\label{eq:local}
\|G_0-b_{00}\|_\infty\le b S/2,\qquad
\|\mathbb E_\zeta G_0-P(\zeta,\cdot)\|_\infty\le C S e^{-cNR^2}
\quad (|\zeta|\le\rho R/2).
\end{equation} The first bound holds for every input. In the second, \(C,c>0\) depend only on \(b,M,\eta\), independently of \(R,S,N,\zeta\).
\end{proposition}

\emph{Proof.} Write \(U_j,W_k\) for the two blocks' product averages. Take \(q=\lfloor\eta NR^2\rfloor\le N\) and form \[
T(u)=\Re\sum_{j+k\le q} b_{jk}(u)U_j\overline{W_k}.
\] Normalization implies \(\int b_{jk}\,d\sigma=0\) for \(j+k>0\) by uniqueness of the real analytic expansion. Thus \(T\) integrates to one. Independence gives the Taylor truncation in expectation, since \mbox{\(b_{kj}=\overline{b_{jk}}\)}.

Let \(p_*\) be the larger of the two sample mean moduli. Choose \(\rho\) first and then \(\eta_0\) so small that \[
M\sum_{\ell\ge1}(\ell+1)[e^{3/2}(\rho+\sqrt{\eta_0})]^\ell<b/2.
\] On \(p_*\le\rho R\), Lemma~\ref{result:3.1} gives \(|T-b_{00}|\le Sb/2\). Keep \(T\) there and use \(b_{00}\) elsewhere to obtain \(G_0\). This proves the pointwise assertions.

For \(|\zeta|\le\rho R/2\) and \(i\ge0\), the event \(2^i\rho R<p_*\le2^{i+1}\rho R\) has probability at most \(8\exp(-c_0 4^i N\rho^2 R^2)\) by Hoeffding's inequality \cite{Hoeffding} applied to both coordinates in each block. On this event, \[
|T-b_{00}|\le MS(q+1)^2[C_0(1+2^i\rho)]^q,\qquad C_0\ge1,
\] by Lemma~\ref{result:3.1}. Decrease \(\eta_0\) until \(\eta_0\sup_{i\ge0}4^{-i}\log[C_0(1+2^i\rho)]\le c_0\rho^2/2\). For \(NR^2\ge1\) summation absorbs the polynomial factor into the exponential and yields 
\begin{equation}\label{eq:clipping}
\sup_u\mathbb E_\zeta|G_0(u)-T(u)|\le CS e^{-c_1 NR^2}
\end{equation} with \(C,c_1>0\) depending only on \(b,M\), uniformly in \(\eta\). For \(NR^2<1\), \(q=0\) and the difference vanishes. The Taylor tail is bounded by \(MS\sum_{\ell>q}(\ell+1)(\rho/2)^\ell\), proving \eqref{eq:local}. \(\square\)

\textbf{Uniform charts and selection.} Write \(f=\Psi\circ\phi_w^{-1}\) and \(f^*(t)=\overline{f(\bar t)}\). The complexified density is \[
\frac{1-f(\zeta)f^*(t)}{(1-\bar u f(\zeta))(1-u f^*(t))}.
\] For centers in a fixed compact subset of \(D\), compactness gives a common radius \(R\) on which \(|f|\) stays uniformly below one. Cauchy estimates give the hypotheses with \(S=1\). For \(w\in K_\delta\), take \(R=c_2\delta\). Indeed \(\phi_w^{-1}(\zeta)=w+2i(\Im w)\zeta/(1-\zeta)\), so for small fixed \(c_2\) the rescaled argument stays in the neighborhood of \(V\) in \eqref{eq:expansion}. Both factors \(f,f^*\) are \(O(\delta^\kappa)\) on the bidisk. The displayed quotient differs from one by \(O(\delta^\kappa)\). Cauchy estimates now give \(S=\delta^\kappa\) with uniform \(M,b\), and \(\|b_{00}-1\|_\infty\le CS\).

Use three blocks of size \(N=\lfloor n/3\rfloor\), ignoring leftovers. After fixing \(\rho\), choose \(\gamma>0\) sufficiently small and take a finite \(\gamma R\)-net with centers in the parameter set. For \(K_\delta\) scale a fixed \(\gamma c_2\)-net in \(V\), so the number of centers is independent of \(\delta\). From the first block select the center whose \(\phi_L\) image is nearest to the empirical mean of \(\phi_L(X)\), breaking ties by index. This mean has expectation \(\phi_L(z)\). All chart distances used here are uniformly comparable to Euclidean distances on the relevant compact subset of \(\mathbb H\). By the triangle inequality, for small enough \(\gamma\), selecting a center with \(|\phi_w(z)|>\rho R/2\) requires pilot error at least \(cR\). Its probability is at most \(Ce^{-cNR^2}\) by \cite{Hoeffding}.

Use the remaining independent blocks in \eqref{eq:local}. For a wrong selection in the scaled case, the first bound in \eqref{eq:local} holds for every input. Hence \[
\|G_0-P_z\|_\infty\le
\|G_0-b_{00}\|_\infty+\|b_{00}-1\|_\infty+\|P_z-1\|_\infty
\le CS
\] uniformly over the selected centers. Thus a wrong selection costs at most \(CS\) in total variation, also for \(S=1\) by the trivial bound. Averaging proves the upper bound in \eqref{eq:budget} and exponential decay on fixed compact sets. For \(n<3\) output \(\sigma\), increasing \(C\) if necessary.

\section{Restoring low frequencies}\label{sec:4}

At fixed \(w\), \eqref{eq:clipping} leaves an error bound exponential in \(N\) with an exponent independent of \(r\). To obtain a rate growing as \(r\) shrinks, we remove the low-degree terms of this error while keeping every conditional density positive.

\begin{proposition}\label{result:4.1}
Fix \(w\in D\) and choose \(0<R<1\) so that \(\phi_w^{-1}(\{|\zeta|\le R\})\subset D\) and the hypotheses of Proposition~\ref{result:3.2} hold with \(S=1\). There is a fixed \(\eta>0\) such that, for \(N=\lfloor n/2\rfloor\) sufficiently large, \(q=\lfloor\eta NR^2\rfloor\) and \(0<r<\min(1/2,R/2)\), 
\begin{equation}\label{eq:frequencies}
\varepsilon_n(B_w(r))\le C(2r)^{q+1}9^N+C(q+2)(r/R)^{q+1}.
\end{equation} Here \(C\) and the threshold for \(N\) may depend on \(\lambda,w,R,\eta\) but are independent of \(r,n\).
\end{proposition}

\emph{Proof.} No pilot is needed. Use two blocks of size \(N\) and write \(\mathbb E_0\) for expectation over the transformed observations under \(\sigma^{\otimes 2N}\), corresponding to \(\zeta=0\). Put \(D_0=G_0-T\). By \eqref{eq:clipping}, \(\sup_u\mathbb E_0|D_0(u)|\le Ce^{-cN}\) uniformly for \(0<\eta\le\eta_0\).

Let \(\Pi_q\) be Fourier projection in the observations onto characters \(\prod_iY_i^{k_i}\) with \(\|k\|_1\le q\). Counting absolute indices and then signs gives at most \[
2^q\binom{2N+q}{q}\le [2e(2N+q)/q]^q
\] characters for \(q\ge1\), and one for \(q=0\). Fix \(\rho\) as in Proposition~\ref{result:3.2}, then choose \(\eta\) small enough that the count is at most \(e^{cN/2}\) for all large \(N\), using \(x\log(1/x)\to0\). These choices and the threshold for \(N\) are independent of \(r\). Each Fourier coefficient is bounded by \(\sup_u\mathbb E_0|D_0(u)|\). Thus \(\|\Pi_q D_0\|_\infty\le Ce^{-cN/2}<b/2\) for large \(N\), and \[
G_1=G_0-\Pi_q D_0=T+(I-\Pi_q)D_0
\] is positive. It is real by conjugate symmetry and integrates to one since \(\int D_0\,d\sigma(u)=0\) for every input.

Independence gives the expectation of a character as \(\zeta^{\sum k_i^+}\bar\zeta^{\sum k_i^-}\), where \(k_i^\pm=\max(\pm k_i,0)\). The product Poisson density has an absolutely convergent Fourier series, so the remaining contribution is bounded by \[
\sup_u\mathbb E_0|D_0(u)|\,(2r)^{q+1}
\sum_{k\in\mathbb Z^{2N}}2^{-\|k\|_1}
=\sup_u\mathbb E_0|D_0(u)|\,(2r)^{q+1}9^N .
\] Adding the Taylor tail, using \(r/R<1/2\), proves \eqref{eq:frequencies}. \(\square\)

Since \(q/n\to\eta R^2/2\), \eqref{eq:frequencies} yields \(\Lambda_-(B_w(r))\ge c\log(1/r)-C\) with constants independent of \(r\).

\section{Lower bounds on the error}\label{sec:5}

For a kernel \(J\) put \(g(x)=\int u\,J(x,du)\) and let \(\varepsilon\) be its worst error on the set under consideration. Then \(|g|\le1\) and \(|\mathbb E_z g-\Psi(z)|\le2\varepsilon\). The continued sample moment is single valued around the loop used below. The continued target moment changes value. We quantify how much of the initial error bound survives the continuation.

\begin{lemma}[propagation]\label{result:5.1}
Suppose a holomorphic germ continues along a fixed finite chain of disks, with each successive branch bounded by \(M\). If its modulus on a nondegenerate real interval inside the first disk is at most \(e_0\le M\), then on a small disk about the final center it is at most \(M^{1-\beta}e_0^\beta\) for some \(\beta\in(0,1)\) depending only on the geometry.
\end{lemma}

\emph{Proof.} Slit a smaller initial disk along a closed subinterval. The two-constants theorem for the logarithm of the modulus gives the bound with exponent equal to the harmonic measure of the slit. This has a positive minimum on a closed disk off the slit. Continue along a compact path in the chain, using disks of common radius \(4h\) small enough to lie in the available charts, with moves of length at most \(h\). Start with an \(h\)-disk in the controlled region. Hadamard's three-circles theorem at radii \(h,2h,4h\) halves the exponent and reaches the next \(h\)-disk. Finitely many moves give the claim, with agreement required only on successive overlaps. The zero-error case follows by uniqueness. \(\square\)

\subsection{Approaching the branch point}\label{sec:5.1}

Fix \(v_0\) interior to \(V\). For real \(\tau\) in a fixed interval about one, \(L+\delta\tau v_0\in K_\delta\). Replace \(z,\bar z\) in the Cauchy density by \(L+\delta\tau v_0,\bar L+\delta\tau\bar v_0\), respectively, using the same complex variable \(\tau\). Relative to \(C_L\) the continued likelihood is \[
\ell_\tau(x)=\left(1+\delta\tau\frac{\Im v_0}{d}\right)
\left(1-\frac{\delta\tau v_0}{x-L}\right)^{-1}
\left(1-\frac{\delta\tau\bar v_0}{x-\bar L}\right)^{-1}.
\] For \(|\tau|\le3\) both unperturbed denominators have modulus at least \(d\), so \(\ell_\tau=1+O(\delta)\) uniformly in \(x\). Holomorphic integration and the identity theorem give \(\mathbb E_L\ell_\tau=1\). Consequently \[
\mathbb E_L|\ell_\tau|^2=1+\mathbb E_L|\ell_\tau-1|^2\le1+C\delta^2.
\] By independence and Cauchy--Schwarz, \(A_n(\tau)=\mathbb E_L[g(X)\prod_i\ell_\tau(X_i)]\) is single valued and holomorphic throughout the disk, bounded by \(\exp(Cn\delta^2)\). For real \(\tau\) in the initial interval, \mbox{\(A_n(\tau)=\mathbb E_{L+\delta\tau v_0}g\)}, giving the initial error bound \(2\varepsilon\).

Continue the target along \(\tau=e^{i\varphi}\), \(0\le\varphi\le2\pi\). By \eqref{eq:expansion} the two branches at one differ by at least \(c\delta^\kappa\) for small \(\delta\). Use Lemma~\ref{result:5.1} on the difference from \(A_n\) with a fixed chain avoiding zero, \(M=C\exp(Cn\delta^2)\ge2\) and \(e_0=2\varepsilon\). Since \(A_n\) returns unchanged, \[
c\delta^\kappa\le 2\varepsilon+M^{1-\beta}(2\varepsilon)^\beta
\le 2M^{1-\beta}(2\varepsilon)^\beta.
\] Taking the infimum gives the lower bound in \eqref{eq:budget}.

\subsection{A fixed interior ball}\label{sec:5.2}

Choose \(w\) inside the ball and put \(z=w+\tau(L-w)\). Start at \(\tau=0\), travel to \(1-\xi_0\) and traverse \(|\tau-1|=\xi_0\) once, for sufficiently small fixed \(\xi_0>0\). The real segment maps into \(D\) by convexity. The direction \(w-L\) lies in the inward cone since \(\Re w>a\) and \(\Re(\bar L w)<|L|^2\). The continued likelihood relative to \(C_w\) is \[
\ell_\tau^{(w)}(x)=\left(1+\tau\frac{\Im(L-w)}{\Im w}\right)
\left(1-\frac{\tau(L-w)}{x-w}\right)^{-1}
\left(1-\frac{\tau(\bar L-\bar w)}{x-\bar w}\right)^{-1}.
\] On the real segment the two moving poles stay at distance at least \(\min(\Im w,d)\) from the real line. The same separation up to a factor two holds on a thin tube and the small loop. The ratios are uniformly bounded there, also as \(|x|\to\infty\). Thus the sample moment is single valued even inside the loop and we may use \(M=Ce^{Cn}\ge2\) for the error along the chain.

At the loop base the branches differ by a fixed \(\gamma_0>0\) by \eqref{eq:chart}, since \(H\) is locally injective and \(e^{2\pi i\alpha}\ne1\). Apply Lemma~\ref{result:5.1} from a fixed interval about zero to the base, both before and after the loop. Taking the smaller exponent gives \(\gamma_0\le2M^{1-\beta}(2\varepsilon)^\beta\). Hence \(\varepsilon_n\ge c e^{-Cn}\) on the ball, and by inclusion on any compact set with interior.

\subsection{A shrinking regular disk}\label{sec:5.3}

Keep the same path and a fixed initial disk \(|\tau|\le R_0\) about zero in the starting chart. Near zero, \[
|\phi_w(w+\tau(L-w))|
=\frac{|\tau|\,|L-w|}{|2i\Im w+\tau(L-w)|}\le C_w'|\tau|.
\] Consequently \([-s,s]\) with \(s=r/C_w'\) maps into \(B_w(r)\) for small \(r\). On the slit disk put \[
\psi_s(\tau)=\log\left|\tau/s+\sqrt{(\tau/s)^2-1}\right|,\qquad
\Delta_s=\min_{|\tau|=R_0}\psi_s(\tau).
\] Choose the branch asymptotic to \(\tau/s\) for the square root at infinity. The harmonic function \(1-\psi_s/\Delta_s\) equals one on the slit and is nonpositive on the outer circle, hence bounds the harmonic measure of the slit from below. Uniformly away from zero, \[
\psi_s(\tau)=\log(2|\tau|/s)+O(s^2/|\tau|^2).
\] On \(|\tau-R_0/4|\le R_0/16\) the difference \(\Delta_s-\psi_s(\tau)\) is bounded below by a positive constant, while \(\Delta_s=\log(1/r)+O(1)\). The initial exponent is therefore at least \(c/\log(1/r)\). The remaining fixed steps to both branches multiply it by fixed positive factors. Thus there exists \(\beta_r\in(0,1)\) with \(\beta_r\ge c/\log(1/r)\) such that \[
\gamma_0\le2M^{1-\beta_r}(2\varepsilon_n(B_w(r)))^{\beta_r},\qquad
M=Ce^{Cn}.
\] Taking logarithms gives \[
-\frac1n\log\varepsilon_n(B_w(r))
\le\frac{\log 2}{n}
+\frac{\log(2/\gamma_0)+(1-\beta_r)\log M}{n\beta_r}.
\] Taking the limsup at fixed \(r\) gives \(\Lambda_+(B_w(r))\le C'\log(1/r)\). Together with Sections~\ref{sec:3} and~\ref{sec:4} this proves Theorem~\ref{result:1.1}. \(\square\)

\section{Joint limits of the budget and the distance}\label{sec:6}

Write \(t=n\delta^2\) and \(\mathcal L_\delta=\log(1/\delta)\). The uniform output \(\sigma\) has worst error of order \(\delta^\kappa\) by \eqref{eq:expansion} and the first moment. Two different questions arise. When can the data improve this error by a factor tending to zero? When can they change its power of \(\delta\)?

Define the continuous function of the scaled budget \[
\Phi=\Phi(n,\delta)=
\begin{cases}
\displaystyle\frac{\mathcal L_\delta}{1+\log(\mathcal L_\delta/t)},
&0<t\le\mathcal L_\delta,\\[2mm]
t,&t>\mathcal L_\delta .
\end{cases}
\]

\begin{theorem}[uniform budget bound]\label{result:6.1}
There exist \(c,C>0\) and \(0<\delta_0<e^{-1}\), depending only on \(\lambda,V\), such that for all \(n\ge1\) and \(0<\delta\le\delta_0\), 
\begin{equation}\label{eq:uniform}
c\delta^\kappa e^{-C\Phi}\le \varepsilon_n(K_\delta)\le C\delta^\kappa e^{-c\Phi}.
\end{equation} In particular \(\varepsilon_n(K_\delta)>0\). For each \(0<\nu<2\), uniformly over \(0<\delta\le\delta_0\) and \(1\le n\le\delta^{-2+\nu}\), 
\begin{equation}\label{eq:small}
\varepsilon_n(K_\delta)\asymp_{\lambda,V,\nu}\delta^\kappa .
\end{equation} For arbitrary integer budgets \(n(\delta)\ge1\), as \(\delta\downarrow0\), 
\begin{equation}\label{eq:criteria}
\begin{aligned}
\varepsilon_n(K_\delta)=o(\delta^\kappa)
&\quad\Longleftrightarrow\quad
\log^+(1/t)=o(\mathcal L_\delta),\\
\frac{\log \varepsilon_n(K_\delta)}{\log\delta}\longrightarrow\kappa
&\quad\Longleftrightarrow\quad
t=o(\mathcal L_\delta),
\end{aligned}
\end{equation} where \(\log^+ x=\max(0,\log x)\).
\end{theorem}

The proof occupies Sections~\ref{sec:6.1}--\ref{sec:6.3}. We first dispose of the large-budget case. When \(t\ge\mathcal L_\delta\), \eqref{eq:budget} gives \eqref{eq:uniform} because \(\delta^{\kappa/\beta}=\delta^\kappa\exp[-(\kappa/\beta-\kappa)\mathcal L_\delta]\). Henceforth let \(t\le\mathcal L_\delta\) and put \(\mathcal R=\mathcal L_\delta/t\ge1\), so \(\Phi=\mathcal L_\delta/(1+\log \mathcal R)\).

We use polynomial approximation and unbiased estimation of monomials, as in the statistical polynomial method \cite{WuYang}. Here continuation around the branch point bounds the approximation error from below. For the upper bound we turn a polynomial statistic into a probability density for each sample.

\subsection{Lower bound}\label{sec:6.1}

We first obtain the polynomial separation constant \(a_*\), then choose the degree multiplier \(A_0\) and the cutoff \(\mathcal R_0\), in that order. Only then do we decrease \(\delta_0\), uniformly in \(n\).

Fix a closed interval \(I\subset[1/2,2]\) about one with \(\tau v_0\in V\) on \(I\), as in Section~\ref{sec:5.1}. On \(I\) the target equals \[
B\delta^\alpha \tau^\alpha+O(\delta^{\kappa+\kappa_1}),
\qquad B=A v_0^\alpha\ne0,\qquad \kappa_1=\min(1,\kappa).
\]

\textbf{Polynomial separation.} For complex polynomials of degree at most \(m\), let \(d_m\) be the best uniform error in approximating \(\tau^\alpha\) on \(I\). There exists \(a_*>0\) such that 
\begin{equation}\label{eq:separation}
d_m\ge e^{-a_*(m+1)}\qquad(m\ge0).
\end{equation} For errors above one the claimed bound is immediate. Consider any polynomial \(p\) of degree at most \(m\) with uniform error \(e_p\le1\), so \(\sup_I|p|\) is bounded independently of \(m\). On \(|\tau|\le3\), Lagrange interpolation at \(m+1\) equally spaced nodes in \(I\) bounds \(|p|\) by \[
\sup_I|p|\left(\frac{5m}{|I|}\right)^m
\sum_{j=0}^m\frac1{j!(m-j)!}
\le \sup_I|p|\left(\frac{10e}{|I|}\right)^m
\] for \(m\ge1\), where \(|I|\) is interval length. The constant case is immediate. Continue \(\tau^\alpha-p(\tau)\) once around zero on a fixed chain in \(0<|\tau|<3\). Its modulus is bounded by \(M_m=\exp(C(m+1))\) there. Lemma~\ref{result:5.1} gives \(|e^{2\pi i\alpha}-1|\le e_p+M_m^{1-\beta}e_p^\beta\) with \(\beta>0\) depending only on \(I\) and the chain, independently of \(m\) and \(p\). This proves \eqref{eq:separation}.

\textbf{Taylor approximation of the sample moment.} For \(T\ge4\) with \(\delta T|v_0|\le d/2\), both moving poles in Section~\ref{sec:5.1} stay at distance at least \(d/2\) from the real line. Thus the likelihood calculation there gives \[
\sup_{|\tau|\le T}|A_n(\tau)|\le\exp(Ct T^2).
\] Indeed \(|\ell_\tau-1|\le C\delta|\tau|\) uniformly, and \(\mathbb E_L\ell_\tau=1\) by continuation. Hence \(\mathbb E_L|\ell_\tau|^2\le1+C\delta^2T^2\) and independence gives the displayed bound. The degree-\(m\) Taylor polynomial at zero therefore has error at most \(2\exp(Ct T^2)(2/T)^{m+1}\) on \(I\). By the triangle inequality and then the infimum over kernels, 
\begin{equation}\label{eq:taylor}
|B|\delta^\kappa d_m
\le 2\varepsilon_n(K_\delta)+C\delta^{\kappa+\kappa_1}
+2\exp(Ct T^2)(2/T)^{m+1}.
\end{equation}

\textbf{Choice of radius and degree.} For \(1\le \mathcal R\le \mathcal R_0\) with any fixed \(\mathcal R_0\), \eqref{eq:budget} suffices since \mbox{\(\mathcal L_\delta\le(1+\log \mathcal R_0)\Phi\)} and \(t\le\mathcal L_\delta\). For \(\mathcal R\ge \mathcal R_0\) choose \[
T=\mathcal R^{1/4},\qquad k=m+1=\lceil A_0\Phi\rceil,\qquad A_0>8(\kappa+2).
\] We choose \(\mathcal R_0\) large after fixing \(A_0\). Since \(n\ge1\), \(\delta T\le\delta^{1/2}\mathcal L_\delta^{1/4}\to0\) uniformly. We may require \(T\ge4\) and \[
\log(T/2)-a_*\ge(1+\log \mathcal R)/8,\qquad
C/\sqrt{\mathcal R}\le1,\qquad
a_*A_0/(1+\log \mathcal R)\le\kappa_1/2,
\] using the constant \(C\) in \eqref{eq:taylor}. Since \(tT^2=\mathcal L_\delta/\sqrt{\mathcal R}\), the ratio of the Taylor remainder in \eqref{eq:taylor} to \(\delta^\kappa e^{-a_*k}\) is at most \[
2\exp\bigl((\kappa+1)\mathcal L_\delta-k(1+\log \mathcal R)/8\bigr)
\le 2e^{-\mathcal L_\delta}.
\] The other remainder divided by the same quantity is at most \(C e^{a_*}\delta^{\kappa_1/2}\), because \(k\le A_0\Phi+1\). Both ratios tend uniformly to zero. Equations \eqref{eq:separation} and \eqref{eq:taylor} now give \(\varepsilon_n(K_\delta)\ge c\delta^\kappa e^{-a_*k}\), proving the lower bound in \eqref{eq:uniform}.

\subsection{Upper bound}\label{sec:6.2}

First fix \(b_0,r_1,r_2\) to determine the approximation disk. The estimates below give \(C_1,C_2,C_3\) uniformly for \(0<a_0\le1\). We can therefore choose \(a_0\) after these constants and then decrease \(\delta_0\) if needed.

\textbf{A single Taylor disk.} The compact set \(V\) lies in the right half-plane. Choose a positive real \(b_0\) greater than \(\max_{v\in V}|v|^2/(2\Re v)\), so \(|v-b_0|<b_0\) throughout \(V\). Fix \[
\max_{v\in V}|v-b_0|<r_1<r_2<b_0.
\] The branch of \(f_0(v)=A v^\alpha\) in \eqref{eq:expansion} extends throughout the right half-plane. Write \(f_0(v)=\sum_{j\ge0}a_j(v-b_0)^j\) on this disk. Cauchy's estimate gives \(|a_j|\le C r_2^{-j}\), and the degree-\(q\) truncation \(P_q\) has uniform error at most \(C(r_1/r_2)^{q+1}\) on \(|v-b_0|\le r_1\). For \(z=L+\delta v\) define \[
y=\frac{2id}{\delta}\phi_L(z)=\frac{2id\,v}{2id+\delta v}=v+O(\delta).
\] For sufficiently small \(\delta\), \(|y-b_0|\le r_1\). Since \(f_0'\) is bounded there, \eqref{eq:expansion} gives 
\begin{equation}\label{eq:disk}
|\delta^\alpha P_q(y)-\Psi(z)|
\le C\delta^\kappa(e^{-c q}+\delta^{\kappa_1}).
\end{equation}

\textbf{Unbiased polynomial statistic.} Take \(q=\lfloor a_0\Phi\rfloor\), where \(0<a_0\le1\) will be fixed below. If \(q=0\), uniform output suffices since \(\Phi<1/a_0\). Otherwise \(1+\log \mathcal R\le a_0\mathcal L_\delta\), whence \(t\ge\mathcal L_\delta\delta^{a_0}\) and \(n\ge\mathcal L_\delta/\delta\). Thus \(n\ge2q\) for small \(\delta\). Split the observations into \(q\) independent blocks of size \(N=\lfloor n/q\rfloor\ge n/(2q)\), ignoring leftovers. In block \(j\) let \(Z_j\) be the average of \((2id/\delta)\phi_L(X)\). Its expectation is \(y\), and \[
\mathbb E_z|Z_j-b_0|^2
\le |y-b_0|^2+4d^2/(\delta^2N)\le C_1(1+q/t)
\] by the unit modulus of \(\phi_L(X)\). With the empty product equal to one, put \[
W=\delta^\alpha\sum_{j=0}^q a_j\prod_{i=1}^j(Z_i-b_0).
\] Then \(\mathbb E_z W=\delta^\alpha P_q(y)\). By independence, the second moment of each product is at most \mbox{\([C_1(1+q/t)]^j\)}. Cauchy--Schwarz and the coefficient bound imply \[
\mathbb E_z|W|^2
\le C\delta^{2\kappa}(q+1)\sum_{j=0}^q
[r_2^{-2}C_1(1+q/t)]^j
\le C\delta^{2\kappa}[C_2(1+q/t)]^q,
\] where \(C_2\ge1\) is independent of \(a_0,n,\delta\).

\textbf{Positivity and the degree budget.} As \(q/t\le \mathcal R\), we can take \(C_3=1+\log(2C_2)\) in \[
q\{1+\log[C_2(1+q/t)]\}\le C_3 q(1+\log \mathcal R)\le C_3 a_0\mathcal L_\delta.
\] Fix \(a_0\) so that \(C_3a_0\le\kappa\) and \(a_0\le\kappa_1\). Then \(\mathbb E_z|W|^2\le C\delta^\kappa e^{-q}\) and \(\delta^{\kappa_1}\le e^{-q}\). Set \mbox{\(W'=W\mathbf{1}_{\{|W|\le1/2\}}\)} and output the density \(1+2\Re(\bar u W')\) relative to \(\sigma\). It is nonnegative and integrates to one. The change in mean is at most \(2\mathbb E_z|W|^2\). By \eqref{eq:disk} and the uniform expansion \[
P_z(u)=1+2\Re(\bar u\Psi(z))+O(\delta^{2\kappa}),
\] the averaged density has uniform error at most \(C\delta^\kappa e^{-c q}\). Since \(q\ge a_0\Phi-1\), this proves the upper bound in \eqref{eq:uniform}.

\subsection{Consequences}\label{sec:6.3}

\textbf{Comparison with \eqref{eq:budget}.} Since \(\mathcal R\ge1+\log\mathcal R\) for \(\mathcal R\ge1\), the definition gives \(t\le\Phi\le t+\mathcal L_\delta\) for every budget. Consequently \eqref{eq:uniform} recovers the upper bound in \eqref{eq:budget} and gives the lower bound \(c\delta^{\kappa+C}e^{-Ct}\), of the form in \eqref{eq:budget} with \(\beta=\kappa/(\kappa+C)\). Sections~\ref{sec:3} and~\ref{sec:5} establish \eqref{eq:budget}. We use \eqref{eq:budget} to prove \eqref{eq:uniform}, which in turn sharpens \eqref{eq:budget} for smaller budgets.

\textbf{Small budgets.} If \(t\le\delta^\nu\), then \(\Phi\le1/\nu\), giving \eqref{eq:small}.

\textbf{Joint limits.} By \eqref{eq:uniform}, \(\varepsilon_n(K_\delta)/\delta^\kappa\to0\) exactly when \(\Phi\to\infty\), and \[
c\Phi-O(1)\le -\log(\varepsilon_n(K_\delta)/\delta^\kappa)\le C\Phi+O(1).
\] Thus the logarithmic exponent tends to \(\kappa\) exactly when \(\Phi=o(\mathcal L_\delta)\).

For \(t\le\mathcal L_\delta\), the difference between \(1+\log(\mathcal L_\delta/t)\) and \(\log^+(1/t)\) lies between one and \(1+\log\mathcal L_\delta\). For \(t>\mathcal L_\delta\), \(\Phi=t\) and \(\log^+(1/t)=0\). Hence \(\Phi\to\infty\) exactly when \(\log^+(1/t)=o(\mathcal L_\delta)\).

Finally \(\Phi/\mathcal L_\delta\to0\) exactly when \(t/\mathcal L_\delta\to0\), directly from the two cases. This proves \eqref{eq:criteria}. \(\square\)

For example, if \(n=\lfloor\delta^{-2}\rfloor\), then \(\Phi\sim\mathcal L_\delta/\log\mathcal L_\delta\). For \(n=\lfloor\delta^{-2}/\mathcal L_\delta\rfloor\) we have \(\Phi\sim \mathcal L_\delta/(2\log\mathcal L_\delta)\). Both budgets give a vanishing relative error while preserving the power \(\kappa\). The sharp constants in the exponent of \eqref{eq:uniform} and equality of the limiting rates in Theorem~\ref{result:1.1} remain open.

\clearpage
\section*{AI use}\label{ai-use}

Claude Opus 5.6 (Anthropic) provided AI review of successive drafts. It proposed the upper prefactor in \eqref{eq:budget}, the small-budget estimate \eqref{eq:small}, a polynomial argument for the logarithmic exponent when \(n\delta^2\to0\), and a uniform bound equivalent to \eqref{eq:uniform}, with proof outlines. ChatGPT (GPT-6.3 Astra) was used for the initial research and for drafting and revising the manuscript. It developed and checked the proofs, derived \eqref{eq:criteria}, and simplified the uniform bounds using a variable continuation radius and independent block estimates on a single Taylor disk. Codex was used to check uniformity in the sample size and to prepare and verify the LaTeX source and PDF.

\end{document}